\documentclass[11pt]{amsart}
\usepackage[letterpaper,hmargin=1.0in,vmargin=.92in,footskip=24pt,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,xcolor}
\definecolor{ink}{RGB}{23,61,104}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Mark Lewko},pdftitle={Stein's weak type multiplier problem for p greater than two}}
\newcommand{\termhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\wh}{\widehat}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Stein's weak type multiplier problem for $p>2$}
\author{Mark Lewko}
\date{}
\begin{document}
\begin{abstract}
For each $2<p<\infty$ we construct a Fourier multiplier on the
circle which is of weak type $(p,p)$ but is unbounded on $L^p$.
This answers a question of Stein for $p>2$ and disproves a conjecture of
Cowling. The same result holds on every infinite locally compact
abelian group, with a continuous multiplier vanishing at infinity.
When the group is compact we can take the operator to map
$L^2$ into weak $L^p$.
The main step is to find a finite set of frequencies for which the
best constant in $\norm f_p\le C\norm f_2$ is arbitrarily large
compared with the best constant in $\norm f_{p,\infty}\le C\norm f_2$
for polynomials with these frequencies.
We obtain this separation on a product of $n$ copies of a fixed
finite group, where the ratio of the two constants for our choice
of frequencies is of order $n^{1/(2p)}$.
\end{abstract}
\maketitle

\section{Introduction}

Let $\T=\R/\Z$ have normalized Lebesgue measure and write
$e(t)=\exp(2\pi i t)$. Given a bounded sequence $m$ on $\Z$, let
\[
 T_m f(x)=\sum_{k\in\Z}m(k)\wh f(k)e(kx).
\]
Suppose that for some $2<p<\infty$ we have
\begin{equation}\label{weak}
 \big|\{x\in\T:|T_m f(x)|>\lambda\}\big|
 \le \frac{C^p}{\lambda^p}\norm f_p^p
 \qquad(\lambda>0)
\end{equation}
for every trigonometric polynomial $f$. Since $T_m$ is bounded on
$L^2$, the Marcinkiewicz interpolation theorem gives
$\norm{T_m f}_r\le C_r\norm f_r$ for $2<r<p$. Does one also have
\begin{equation}\label{strong}
 \norm{T_m f}_p\le C'\norm f_p?
\end{equation}

Stein asked whether weak type $(p,p)$ implies strong type $(p,p)$
for translation invariant operators. See Bergh and L\"ofstr\"om~\cite[p.~170]{bl}
for the question on Euclidean space and Szwarc~\cite[p.~184]{szwarc}
for the formulation on locally compact groups.
For $1<p<2$, Zafran~\cite{zafran} constructed counterexamples on
$\T$, $\R$ and $\Z$. Cowling and Fournier~\cite{cf} extended this
result to every infinite locally compact group.

At $p=2$, Cowling~\cite[Theorem~5.4]{cowling} proved that the
implication holds on amenable groups. He conjectured that it continues
to hold for $p>2$ on these groups~\cite[p.~184]{szwarc}.
Szwarc~\cite{szwarc2,szwarc} gave counterexamples on nonabelian
free groups, first for $p=2$ and then for $p>2$. He pointed out that
for $p>2$ the question remained open even on $\Z$.
Ash~\cite[p.~688, Question~4]{ash} also asked the question for
$p>2$. We give a negative answer.

\begin{theorem}\label{abel}
Let $2<p<\infty$ and let $G$ be an infinite locally compact abelian
group. There is an $m\in C_0(\wh G)$ such that the Fourier multiplier
$T_m$ is of weak type $(p,p)$ but is unbounded on $L^p(G)$.
\end{theorem}

Here $\wh G$ is the dual group and $\wh{T_m f}=m\wh f$ for $f\in L^2(G)$.
In particular, on $\T$ we may take $m(k)\to0$ as $|k|\to\infty$.
On $\R$ we obtain a continuous function vanishing at infinity and
on $\Z$ a continuous function on $\T$.
If $G$ is compact, we show in Section~\ref{compact} that one can
replace $\norm f_p$ on the right of~\eqref{weak} by $\norm f_2$.

As Ash~\cite[p.~688]{ash} observed, one obtains a related result by duality. Put
$q=p/(p-1)$ and let $S$ be one of Zafran's examples at $q$.
For $\mu(E)<\infty$ the weak estimate gives
\[
 |\langle Sf,\1_E\rangle|\le \int_E |Sf|\,d\mu
 \lesssim \mu(E)^{1/p}\norm f_q.
\]
Thus $\norm{S^*\1_E}_p\lesssim\norm{\1_E}_p$, although $S^*$ is
unbounded on $L^p$. This gives a strong estimate on characteristic
functions. In~\eqref{weak} we need a weak estimate for arbitrary $f$.

\termhead{The idea of the proof.}
Fix $2<p<\infty$. Write $\norm h_{p,\infty}=\sup_{\lambda>0}\lambda\mu\{|h|>\lambda\}^{1/p}$.
For a linear operator $T$ let $W_p(T)$ and $M_p(T)$ denote the best constants
in~\eqref{weak} and~\eqref{strong}, respectively, on the group in question.
We first construct multipliers on finite abelian groups for which
$M_p(T)/W_p(T)$ is arbitrarily large.

Let $S$ be a finite set of characters of a compact abelian group with
normalized Haar measure. Consider the best constants in
\[
 \norm f_p\le K\norm f_2,\qquad
 \norm f_{p,\infty}\le K_w\norm f_2,\qquad
 \operatorname{supp}\wh f\subseteq S.
\]
The first is the usual $\Lambda(p)$ constant of $S$ in the terminology
of Rudin~\cite{rudin}. For related estimates with Lorentz norms see
Grinnell~\cite{grinnell}.

Take a multiplier $T$ whose symbol is an arbitrary choice of signs on
$S$ and zero elsewhere. Then
\[
 \norm{Tf}_{p,\infty}\le K_w\norm{Tf}_2
 \le K_w\norm f_2\le K_w\norm f_p.
\]
On the other hand, if $g$ attains the first constant and
$\norm g_2=1$, we can choose the signs so that $\norm{Tg}_p\lesssim_p1$
by Khintchine's inequality. Applying $T$ a second time gives back
$g$, which has $L^p$ norm $K$.

It thus suffices to make $K/K_w$ large. We take the group to be $H^n$,
where $H$ is a fixed finite abelian group of sufficiently large order,
and take $S$ to consist of the characters which are nontrivial in
every coordinate. We will show that $K/K_w$ is of order $n^{1/(2p)}$.
One function attaining $K$ is a product of $n$ copies of a function
taking just two values. Its $p$th moment is distributed over its
level sets according to a binomial law. The largest of these
contributions is of order $n^{-1/2}$ times the total. The main point
is to prove the corresponding weak estimate for \emph{every}
polynomial with frequencies in $S$.

To pass to the integers, we first extend a multiplier on
$(\Z/r\Z)^n$ to a convolution on $\Z^n$. A large box in $\Z^n$ can
then be identified with a subset of $\Z$ in such a way that the
additions occurring in the convolution are preserved. Keeping track
of the size of the box gives
\[
 \sup_{T\ne0}\frac{M_p(T)}{W_p(T)}
 \gtrsim_p\left(\frac{\log N}{\log\log N}\right)^{1/(2p)}
\]
for the Fourier multipliers on $\Z/N\Z$ and all sufficiently large $N$.

\termhead{Other groups.}
For a locally compact group $G$ we use left Haar measure and write
$C_k f(x)=k*f(x)=\int_G k(y)f(y^{-1}x)\,d\mu(y)$.
These operators commute with the right translations $f(x)\mapsto f(xz)$.
We deduce Theorem~\ref{abel} from the following result.

\begin{theorem}\label{main}
Let $2<p<\infty$. Suppose $G$ is a locally compact group containing
an infinite abelian subgroup or finite subgroups of arbitrarily large
order. There is a linear operator $T$ commuting with right translations
which is bounded on $L^2(G)$, is of weak type $(p,p)$ and is unbounded
on $L^p(G)$. Moreover, there are $k_j\in C_c(G)$ such that
\[
 M_2(T-C_{k_j})+W_p(T-C_{k_j})\longrightarrow 0.
\]
\end{theorem}

Every nondiscrete locally compact group contains a nondiscrete
closed abelian subgroup by Dales, Lau and Strauss~\cite[Theorem~8.14]{dls}.
The only infinite groups left out by Theorem~\ref{main} are discrete
torsion groups whose finite subgroups have uniformly bounded order.

\medskip
\noindent\textbf{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive discussions with OpenAI's ChatGPT. ChatGPT played a substantial role in developing the proofs, checking the arguments and examples, and drafting and revising the manuscript. The author takes responsibility for the contents of the paper.

\section{A finite version of the problem}

Let $\Omega$ be a set of $r$ elements. Write $V_n$ for the functions on $\Omega^n$
with sum zero in each variable for every choice of the other variables.
Put
\[
 a=\sqrt{\frac{r-1}{r}},\qquad b=\frac{1}{\sqrt{r(r-1)}},\qquad
 A=(a^p+(r-1)b^p)^{1/p}.
\]
We use counting measure throughout this section.

\begin{theorem}\label{restriction}
For $2<p<\infty$, $r\ge r_0(p)$ and $n\ge1$,
\[
 \sup_{0\ne f\in V_n}\frac{\norm{f}_{p}}{\norm{f}_2}=A^n,
 \qquad
 \sup_{0\ne f\in V_n}\frac{\norm{f}_{p,\infty}}{\norm{f}_2}
 \asymp_{p,r} n^{-1/(2p)}A^n .
\]
Both lower bounds are given by the same function.
\end{theorem}

Write $u=(a,-b,\ldots,-b)$ and $g_n(x)=\prod_{j=1}^n u(x_j)$,
where we have identified $\Omega$ with $\{1,\ldots,r\}$. Clearly
$g_n\in V_n$, $\norm{g_n}_2=1$ and $\norm{g_n}_p=A^n$.
If $|g_n(x)|=a^{n-k}b^k$, then exactly $k$ of the coordinates of $x$
are different from $1$. Hence
\begin{equation}\label{bin}
 \frac1{A^{np}}\sum_{|g_n(x)|=a^{n-k}b^k}|g_n(x)|^p
 =\binom nk (1-\theta)^{n-k}\theta^k,\qquad
 \theta=\frac{(r-1)b^p}{A^p}.
\end{equation}
The largest term on the right is comparable to $n^{-1/2}$ by Stirling's
formula, with constants depending on $p$ and $r$. Taking a threshold
just below the corresponding value of $|g_n|$ gives the lower bound
for the weak norm.

We would like to compare the distribution of an arbitrary $f\in V_n$
of norm one in $L^2$ with that of $g_n$. For this purpose it is
convenient to weight the contribution of each point to the $p$th
moment according to how close $|f(x)|$ is to $\lambda$ on a logarithmic scale. Fix $\eps=(p-2)/2$ and put
\[
 \psi(t)=\frac{1}{\cosh(\eps t)},\qquad
 F_\lambda(x)=x^p\psi(\log(x/\lambda))\quad(x>0),\qquad F_\lambda(0)=0 .
\]
The reason for this choice is that the weight decays exponentially
in $|\log(x/\lambda)|$ while $F_\lambda$ is increasing and
$F_\lambda(cx)=c^p F_{\lambda/c}(x)$ for $c>0$. This last identity
will allow us to argue by induction on $n$.
We will prove that for every $\lambda>0$,
\begin{equation}\label{comparison}
 \sum_x F_\lambda(|f(x)|)\le \sum_x F_\lambda(|g_n(x)|).
\end{equation}
Since $F_\lambda(\lambda)=\lambda^p$, the left hand side dominates
$\lambda^p\#\{x:|f(x)|>\lambda\}$. On the right hand side, we may
sum over the levels in~\eqref{bin}. Since $a/b=r-1$, we obtain
\[
 \sum_x F_\lambda(|g_n(x)|)
 \lesssim_{p,r}\frac{A^{np}}{\sqrt n}
 \sum_{k=0}^n\psi\big(\log(a^n/\lambda)-k\log(r-1)\big)
 \lesssim_{p,r}\frac{A^{np}}{\sqrt n}.
\]
The last inequality follows from the exponential decay of $\psi$.
This proves the weak estimate. To obtain the strong estimate with
the sharp constant, integrate~\eqref{comparison} against
$d\lambda/\lambda$ and use
\[
 \int_0^\infty F_\lambda(x)\,\frac{d\lambda}{\lambda}
 =x^p\int_\R\psi(t)\,dt.
\]

To prove~\eqref{comparison} we write $f_i=f(i,\cdot)$ and
$d_i=\norm{f_i}_2$. Since $\sum_i f_i=0$, each $d_i$ is at most
the sum of the others. This is the only consequence of cancellation
we will need.

\begin{lemma}\label{one}
Let $d_1,\ldots,d_r\ge0$ satisfy $\sum_i d_i^2=1$ and
$2\max_i d_i\le\sum_i d_i$. If $r$ is sufficiently large in terms
of $p$, then for every $\lambda>0$,
\[
 \sum_i F_\lambda(d_i)\le F_\lambda(a)+(r-1)F_\lambda(b).
\]
\end{lemma}

\begin{proof}
Put $F(x)=F_\lambda(x)/F_\lambda(1)$ and $s=p-\eps>2$.
Since
\[
 \frac{xF'(x)}{F(x)}=p-\eps\tanh(\eps\log(x/\lambda)),
\]
we have, uniformly in $\lambda$ and for $0<x\le1$,
\[
 x^{p+\eps}\le F(x)\le x^s,\qquad
 s x^{p+\eps-1}\le F'(x)\le(p+\eps)x^{s-1},\qquad
 |F''(x)|\lesssim_p x^{s-2}.
\]
For the last estimate differentiate the preceding identity once more.

Reorder so $d=d_1=\max_i d_i$. By Cauchy--Schwarz,
$d^2\le(r-1)(1-d^2)$, so $d\le a$. Fix a small $\eta\in(0,1/2)$.
If $d\le1-\eta$, then
$\sum_i F(d_i)\le d^{s-2}\le(1-\eta)^{s-2}$,
whereas $F(a)\ge a^{p+\eps}\to1$ as $r\to\infty$.

Suppose now that $d>1-\eta$. Put $\Delta=a^2-d^2$.
Decreasing the largest entry from $a$ to $d$ costs
$F(a)-F(d)\gtrsim_p\Delta$. We show that the gain in the remaining
entries is smaller. Since $(r-1)b=a$ and $\sum_{i>1}d_i\ge d$,
\[
 \sum_{i>1}(d_i-b)^2
 =\Delta+2b\Big(a-\sum_{i>1}d_i\Big)
 \le\Delta+2b(a-d)\le 3\Delta .
\]
Also $2b\sum_{i>1}(d_i-b)=\Delta-\sum_{i>1}(d_i-b)^2\le\Delta$.
Both $b$ and the $d_i$ for $i>1$ are at most $\sqrt{2\eta}$.
Taylor's formula at $b$ therefore gives
\[
 \sum_{i>1}\big(F(d_i)-F(b)\big)
 \le \frac{F'(b)}{2b}\Delta+C_p(2\eta)^{(s-2)/2}\Delta
 \lesssim_p (2\eta)^{(s-2)/2}\Delta .
\]
Taking $\eta$ sufficiently small and then $r$ sufficiently large
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{restriction}]
It remains to prove~\eqref{comparison}. We argue by induction on $n$.
For $n=1$ this is Lemma~\ref{one}. For $n>1$ use the notation
$f_i,d_i$ above. Since $f_i/d_i$ belongs to $V_{n-1}$ when $d_i>0$,
the induction hypothesis at $\lambda/d_i$ gives
\[
 \sum_y F_\lambda(|f_i(y)|)
 \le\sum_y F_\lambda(d_i|g_{n-1}(y)|).
\]
Here we used $F_\lambda(cx)=c^p F_{\lambda/c}(x)$ for $c>0$.
The inequality also holds when $d_i=0$.

Now fix $y$ and put $c=|g_{n-1}(y)|$. By the same scaling identity
and Lemma~\ref{one} at $\lambda/c$,
\[
 \sum_i F_\lambda(cd_i)
 \le F_\lambda(ca)+(r-1)F_\lambda(cb)
 =\sum_i F_\lambda(|g_n(i,y)|).
\]
Summing in $y$ proves~\eqref{comparison}.
\end{proof}

\section{From sets of characters to multipliers}

\begin{lemma}\label{sign}
Let $S$ be a nonempty finite set of characters of a compact abelian
group with Haar measure one, and let $K,K_w$ be as in the introduction. There is a
multiplier $T$ with symbol supported on $S$ such that
\[
 \norm{Tf}_{p,\infty}\le\norm f_2,\qquad M_2(T)\le1,\qquad
 \norm{Th}_p\gtrsim_p (K/K_w)\norm h_p.
\]
Here $f\in L^2$ is arbitrary and $h\ne0$ is some polynomial with spectrum in $S$.
\end{lemma}
\begin{proof}
Let $g$ have spectrum in $S$ with $\norm g_2=1$ and $\norm g_p=K$.
Choose independent random variables $\varepsilon_\gamma$,
$\gamma\in S$, each equal to $1$ or $-1$ with probability $1/2$.
Let $R$ have symbol $\varepsilon_\gamma$ on $S$ and zero elsewhere.
By Khintchine's inequality at each point and Parseval's identity,
\[
 \E\norm{Rg}_p^p
 \lesssim_p\Big(\sum_{\gamma\in S}|\wh g(\gamma)|^2\Big)^{p/2}=1.
\]
Fix signs for which $\norm{Rg}_p\lesssim_p1$. Take $h=Rg$ and $T=R/K_w$.
Then $Th=g/K_w$, so the last estimate follows. The first two follow
from $\norm{Rf}_{p,\infty}\le K_w\norm{Rf}_2\le K_w\norm f_2$
and $K_w\ge1$, as is seen by testing on a character.
\end{proof}

\begin{corollary}\label{product}
Let $H$ be a finite abelian group of order $r\ge r_0(p)$. There is
a multiplier $T$ on $H^n$ satisfying
\[
 W_p(T)\le1,\qquad M_2(T)\le1,\qquad M_p(T)\gtrsim_{p,r} n^{1/(2p)}.
\]
\end{corollary}
\begin{proof}
Take $S=(\wh H\setminus\{1\})^n$, where $1$ denotes the trivial
character. Averaging in the $j$th variable retains precisely the
Fourier coefficients with trivial $j$th coordinate. Thus the
polynomials with spectrum in $S$ are exactly the functions in $V_n$.
Changing from counting measure to probability measure multiplies
both suprema in Theorem~\ref{restriction} by $r^{n(1/2-1/p)}$.
Their ratio is unchanged, so Lemma~\ref{sign} gives the result.
\end{proof}

In particular, on $\mathbb F_\ell^m$ for a fixed prime $\ell$ and sufficiently large $m$ we have
\[
 \sup_{T\ne0} M_p(T)/W_p(T)\gtrsim_{p,\ell}(\log N)^{1/(2p)},
 \qquad N=\ell^m.
\]
Indeed choose $k$ so that $\ell^k\ge r_0(p)$ and use
$\lfloor m/k\rfloor$ groups of $k$ coordinates, acting separately
for each value of the remaining coordinates. The weak estimate
follows by adding the distribution functions at any fixed level.
On any group of order $N$ the elementary upper bound is
$(\sum_{j=1}^N 1/j)^{1/p}$. With counting measure the $j$th largest
value of $|h|$ is at most $j^{-1/p}\norm h_{p,\infty}$.

\section{Cyclic groups and transference}

Our next goal is to obtain a similar estimate on $\Z/N\Z$. We first
pass from $(\Z/r\Z)^n$ to $\Z^n$ and then represent a box in $\Z^n$
by integers written to a sufficiently large base. We include the
transference argument since the size of this box determines the
bound we obtain. The upper estimates in the following lemma use
the transference principle of Calder\'on~\cite{cal} and Coifman
and Weiss~\cite{cw}.

\begin{lemma}\label{trans}
Let $\Gamma$ be $\Z^n$ or a finite abelian group and let
$\pi:\Gamma\to G$ be a homomorphism into a locally compact group.
Given a finitely supported kernel $c$ on $\Gamma$, put
\[
 Sv(j)=\sum_k c(k)v(j-k),\qquad
 \widetilde S f(x)=\sum_k c(k) f(\pi(k)^{-1}x).
\]
Then $W_p(\widetilde S)\le W_p(S)$ and $M_2(\widetilde S)\le M_2(S)$.
If $v$ is nonzero and finitely supported and $\pi$ is injective on
$\operatorname{supp}v\cup(\operatorname{supp}v+\operatorname{supp}c)$,
then $M_p(\widetilde S)\ge\norm{Sv}_p/\norm v_p$.
\end{lemma}
\begin{proof}
First let $\Gamma=\Z^n$ and use counting measure. Write $Q_L=[-L,L]^n\cap\Z^n$, and take $D$ with
$\operatorname{supp}c\subset Q_D$. For fixed $x$ apply the weak
estimate on the lattice to the sequence
$\1_{Q_{L+D}}(j)f(\pi(j)x)$. Its output on $Q_L$ equals
$\widetilde S f(\pi(j)x)$. Integrating in $x$ and using left invariance gives
\[
 \lambda^p |Q_L|\mu\{|\widetilde S f|>\lambda\}
 \le W_p(S)^p |Q_{L+D}| \norm f_p^p .
\]
Letting $L$ tend to infinity gives the weak estimate. Replacing
the level counts by sums of squares gives the $L^2$ estimate.
For finite $\Gamma$ use the whole group in place of both boxes.

For the lower bound take a relatively compact open neighborhood $U$
of the identity such that the sets $\pi(j)U$ are disjoint for $j$
in the indicated finite set. Then
\[
 \widetilde S\Big(\sum_j v(j)\1_{\pi(j)U}\Big)
 =\sum_j Sv(j)\1_{\pi(j)U}.
\]
Both norms acquire the factor $\mu(U)^{1/p}$, proving the claim.
In particular, the image of $\pi$ need not be closed.
\end{proof}

We will use the equivalent Banach norm on weak $L^p$ given by
\[
 \norm h^*_{p,\infty}=\sup_{0<\mu(E)<\infty}
       \mu(E)^{-1/q}\int_E|h|\,d\mu,\qquad q=p/(p-1).
\]
Integrating the distribution function gives
$\norm h_{p,\infty}\le\norm h^*_{p,\infty}\le q\norm h_{p,\infty}$.
In particular an average of operators with weak bound one has
weak bound at most $q$.

\begin{proposition}\label{cyclic}
For every sufficiently large $N$ there is a multiplier $T$ on
$\Z/N\Z$ satisfying
\[
 W_p(T)\le q,\qquad M_2(T)\le1,\qquad
 M_p(T)\gtrsim_p \left(\frac{\log N}{\log\log N}\right)^{1/(2p)}.
\]
On $\Z$ one can take $M_p(T)$ arbitrarily large under the first
two conditions, even for finitely supported convolutions.
\end{proposition}

\begin{proof}
Fix $r=r(p)\ge r_0(p)$ and let $T_0$ be the multiplier from
Corollary~\ref{product} on $(\Z/r\Z)^n$. Put $Q=\{0,\ldots,r-1\}^n$.
For each $h\in Q$, partition $\Z^n$ into the sets
$h+rj+Q$, $j\in\Z^n$. On each set apply $T_0$, identifying the
points with their residues modulo $r$. Denote the resulting
operator by $S_h$. Adding the weak estimates over the sets of
the partition gives $W_p(S_h)\le1$. Similarly $M_2(S_h)\le1$.

Average the $S_h$ over $h\in Q$. Since $T_0$ commutes with
translations modulo $r$, translating by $k$ takes the partition
and the operator for $h$ to those for $h+k$ modulo $r$.
Thus the average $S$ is a convolution. Its kernel is supported on
$Q-Q$, and $W_p(S)\le q$, $M_2(S)\le1$.

Why does $S$ still have large $L^p$ norm? On an $r$-periodic input
every $S_h$ gives the same periodic output, namely the action of
$T_0$ on one period. Extend a function attaining $M_p(T_0)$
periodically and truncate it to $\{0,\ldots,Kr-1\}^n$, where $K=4n$.
Call the resulting function $v$. On $\{r,\ldots,(K-1)r-1\}^n$ the
output is unchanged. Comparing the number of periods gives
\[
 \frac{\norm{Sv}_p}{\norm v_p}\ge
 (1-2/K)^{n/p}M_p(T_0)\gtrsim_p n^{1/(2p)}.
\]

Put $L=(K+2)r$. The input support and its sum with the kernel support fit
in a translate of $\{0,\ldots,L-1\}^n$. The homomorphism
$j\mapsto\sum_{i=1}^n j_i L^{i-1}$ is injective on this box both in
$\Z$ and modulo any $N\ge L^n$. Apply Lemma~\ref{trans} and choose
$n=\lfloor\log N/(2\log\log N)\rfloor$ for large $N$.
Indeed $n\log L=(1/2+o(1))\log N$. For the integers there is no
upper bound on $n$.
\end{proof}

\section{Infinite groups}

\begin{proof}[Proof of Theorem~\ref{main}]
We first find convolutions $S$ on $G$ by finite sums of point masses with
\[
 M_2(S)\le1,\qquad W_p(S)\le q,\qquad M_p(S)\ \text{arbitrarily large}.
\]
If $G$ has an element of infinite order or elements of arbitrarily
large finite order, this follows from Proposition~\ref{cyclic} and
Lemma~\ref{trans} applied to the cyclic subgroup inclusions. On $\Z$
we may use finitely supported test functions by density.

Suppose the orders of elements are bounded. We have finite subgroups
of arbitrarily large order, since in an infinite abelian subgroup
every finite set generates a finite subgroup. We claim that for some
fixed prime $\ell$ the group $G$ contains copies of $\mathbb F_\ell^m$
for arbitrarily large $m$. This will suffice by Corollary~\ref{product}
and Lemma~\ref{trans}, taking $H=\mathbb F_\ell^k$ with $\ell^k\ge r_0(p)$.

Only finitely many primes can occur by
Cauchy's theorem, so some Sylow $\ell$-subgroups $P$ have unbounded order.
Choose a maximal abelian normal subgroup $D$ in each $P$.
We claim that the centralizer $C_P(D)$ equals $D$. Otherwise $C_P(D)/D$ is a nontrivial normal subgroup
of the $\ell$-group $P/D$ and meets its center nontrivially, by counting
conjugation orbits. A central element of order $\ell$ in this intersection
lifts to an element commuting with $D$ which generates with $D$ a larger
abelian normal subgroup. Thus $P/D$ embeds in $\operatorname{Aut}(D)$,
so the orders of $D$ are unbounded. The decomposition of finite abelian
$\ell$-groups into cyclic factors and the bound on their exponents give
the assertion. Indeed, the number of cyclic factors tends to infinity
along a subsequence and each contributes a subgroup of order $\ell$.

We next replace the point masses by continuous functions. Choose
$f$ of norm one in $L^p$ with $\norm{Sf}_p>M_p(S)/2$.
If $u\in C_c(G)$ is nonnegative with integral one and sufficiently
small support about the identity, then $\norm{S C_u f}_p>M_p(S)/2$
since $C_u f\to f$ in $L^p$. On the other hand $C_u$ is a contraction
on both $L^2$ and $L^p$. Thus $S C_u=C_{Su}$ has the desired bounds
and $Su\in C_c(G)$.

Finally let $X$ be the closure of the convolutions $C_k$, $k\in C_c(G)$,
in the sum of the $L^2$ operator norm and the norm from $L^p$ to
weak $L^p$, using $\norm{\cdot}_{p,\infty}^*$ on the range.
This is a Banach space. Indeed we may take the closure in the product
of the two operator spaces. The limiting operators agree on
$L^2\cap L^p$ since both limits give convergence in measure.
They commute with right translations since each fixed right translation
is bounded on all three spaces.

If every element of $X$ were bounded on $L^p$, the inclusion
$X\to\mathcal L(L^p,L^p)$ would have closed graph by the continuous
embedding $L^p\subset L^{p,\infty}$. The closed graph theorem would give
$M_p(C_k)\lesssim M_2(C_k)+W_p(C_k)$ for all $k\in C_c(G)$,
contrary to the examples just constructed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{abel}]
When $G$ is abelian, Plancherel's theorem gives
\[
 \norm{\wh k_i-\wh k_j}_\infty=M_2(C_{k_i}-C_{k_j}).
\]
Thus the symbols of the approximating convolutions in
Theorem~\ref{main} converge uniformly to some $m\in C_0(\wh G)$
by the Riemann--Lebesgue lemma. The $L^2$ limit is $T_m$, which
agrees with the weak type limit on $L^2\cap L^p$ as above.
Since this intersection is dense in $L^p$, the weak type extension
of $T_m$ is the operator of Theorem~\ref{main}.
For the more general fact that convergence in the weak type multiplier
norm alone implies convergence of the symbols in $L^\infty$, see
Asmar, Berkson and Gillespie~\cite[Theorem~1.1 and Corollary~2.3]{abg}.
\end{proof}

\section{A stronger result on compact abelian groups}\label{compact}

There is a difference between a weak type $(p,p)$ estimate and
boundedness on weak $L^p$ itself. On a noncompact group Colzani
\cite[Theorem~B]{colzani} showed that a translation invariant linear
operator bounded on weak $L^p$ is bounded on $L^p$. On compact groups
the same implication holds for $1<p<2$ by a theorem of
Shteinberg~\cite{shteinberg}. We give a counterexample for $p>2$.

\begin{theorem}\label{compactthm}
Let $G$ be an infinite compact abelian group and $2<p<\infty$.
There is an $m\in c_0(\wh G)$ such that $T_m$ maps $L^2(G)$
boundedly into $L^{p,\infty}(G)$ but is unbounded on $L^p(G)$.
In particular $T_m$ is bounded on $L^{p,\infty}(G)$.
\end{theorem}

\begin{proof}
Normalize Haar measure to have mass one, so that $L^{p,\infty}\subset L^2$.
We first explain how to combine finite examples to obtain a single
multiplier. It suffices to find finite sets $S\subset\wh G$ for which $K/K_w$ is
arbitrarily large. Indeed, by Lemma~\ref{sign} we may choose multipliers
$T_j$ with finite spectra $S_j$, norms at most one from $L^2$ to weak
$L^p$, and functions $h_j$ of $L^p$ norm one with spectrum in $S_j$
such that $\norm{T_jh_j}_p>4^j$. Translating the $S_j$ in $\wh G$ we may
assume they are disjoint, since translation of the symbol amounts to
conjugating the operator by multiplication by a character. We multiply
$h_j$ by the same character.
The series $T=\sum_{j\ge1}2^{-j}T_j$ converges in the operator norm
from $L^2$ to weak $L^p$ and has symbol in $c_0(\wh G)$ since the
symbols are bounded by one. The disjointness gives
\[
 \norm{Th_j}_p=2^{-j}\norm{T_jh_j}_p>2^j.
\]

For example, on $H^{\mathbb N}$ with $H$ as in
Corollary~\ref{product}, one can simply use the sets
$(\wh H\setminus\{1\})^n$ on the first $n$ coordinates.
If the orders of elements of $\wh G$ are bounded, then $\wh G$
contains copies of $\mathbb F_\ell^m$ of arbitrarily large rank
for some prime $\ell$, as in the proof of Theorem~\ref{main}.
By duality $G$ has these groups as quotients. Pulling back functions
from a quotient preserves their distributions, so the sets in the
proof of Corollary~\ref{product} suffice.

Suppose now that $\wh G$ has elements of arbitrarily large order,
where we allow infinite order. We first find the required sets on
$\T^n$ and then show how to realize them on $G$. On $\T^n$ take the frequencies
$\{0,1\}^n$. Put $u(t)=(1+e(t))/\sqrt2$ and
$g_n(x)=\prod_{j=1}^n u(x_j)$. We claim that if $f$ has these
frequencies and $\norm f_2=1$, then
\begin{equation}\label{circle}
 \int_{\T^n} F_\lambda(|f|)\le \int_{\T^n} F_\lambda(|g_n|)
 \qquad(\lambda>0).
\end{equation}
The proof is the same as that of~\eqref{comparison} with a different
one variable inequality. Write $f(t,y)=f_0(y)+e(t)f_1(y)$. Then
\[
 d(t)^2=\norm{f(t,\cdot)}_2^2=1+\rho\cos(2\pi t+\alpha),
 \qquad 0\le\rho\le1,
\]
since $\norm{f_0}_2^2+\norm{f_1}_2^2=1$ and
$\rho=2|\langle f_0,f_1\rangle|$.

The function $P(v)=F_\lambda(\sqrt v)$ is convex. Indeed, with
$w=\tanh(\eps\log(\sqrt v/\lambda))$ we have for $v>0$
\[
 4v^2P''(v)/P(v)
 =(p-\eps w)(p-2-\eps w)-\eps^2(1-w^2)
 \ge (p-\eps)(p-2-\eps)-\eps^2=2\eps .
\]
For any $c\ge0$ the integral of $P(c^2(1+\rho\cos(2\pi t)))$
over $\T$ is therefore even and convex in $\rho$, so is largest
on $[-1,1]$ at $\rho=1$. Consequently
\[
 \int_\T F_\lambda(c d(t))\,dt\le
 \int_\T F_\lambda(c|u(t)|)\,dt .
\]
This proves~\eqref{circle} for $n=1$. For the induction step apply
the hypothesis in the $y$ variables to $f(t,\cdot)/d(t)$ at
$\lambda/d(t)$ whenever $d(t)>0$. As in the finite case this gives
\[
 \int_{\T^n} F_\lambda(|f|)
 \le \int_{\T^{n-1}}\int_\T
 F_\lambda(d(t)|g_{n-1}(y)|)\,dt\,dy .
\]
Use the preceding inequality with $c=|g_{n-1}(y)|$ to obtain~\eqref{circle}.

Put $B=\norm u_p$. Choose $t$ with probability density
$|u(t)|^p/B^p$ on $\T$ and let $X=\log|u(t)|$.
For independent copies $X_1,\ldots,X_n$ we have
\[
 B^{-np}\int_{\T^n} F_\lambda(|g_n|)
 =\E\psi(X_1+\cdots+X_n-\log\lambda).
\]
Since $|u(t)|=\sqrt2|\cos\pi t|$, $X$ is nonconstant with finite
second moment. By the central limit theorem the
probability that the sum belongs to an interval of fixed length tends
to zero uniformly over the interval. Indeed, after centering and
normalizing, the distribution functions converge uniformly to the
continuous normal distribution function and the interval lengths
tend to zero. Given $R>0$, the expectation is at most
\[
 \sup_{s\in\R}\Pr(|X_1+\cdots+X_n-s|\le R)+\sup_{|t|>R}\psi(t).
\]
Taking $n$ large and then letting $R\to\infty$ shows that the
expectation is $o(1)$ uniformly in $\lambda$. By~\eqref{circle} and
the majorization of the level count this gives $K_w=o(B^n)$,
whereas $K\ge B^n$ by testing on $g_n$.

Finally fix $n$ and take an integer $L\ge2$. On the circle we replace the $n$ independent
variables by $x,Lx,\ldots,L^{n-1}x$. Thus the frequencies we use are
\[
 \Big\{\sum_{j=1}^n a_j L^{j-1}:a_j\in\{0,1\}\Big\}.
\]
In general, choose a character $\chi_L:G\to\T$ of order greater than $L^{n+1}$
and consider the map
\[
 x\mapsto(\chi_L(x),L\chi_L(x),\ldots,L^{n-1}\chi_L(x)).
\]
The image measures converge weakly to Haar measure on $\T^n$ as
$L\to\infty$. Indeed, for fixed $0\ne k\in\Z^n$ we eventually have
$0<|\sum_j k_j L^{j-1}|<L^{n+1}$, so the corresponding character has
integral zero.

The frequencies in $\{0,1\}^n$ pull back to distinct characters, so
$L^2$ norms are preserved. The integrals of $|g_n|^p$ converge.
For $F_\lambda(|f|)$ convergence is uniform over $\lambda>0$ and
$\norm f_2=1$, by applying weak convergence to a finite net in $C(\T^n)$.
Indeed the coefficient sphere is compact, $|f|\le2^{n/2}$, and
$F_\lambda$ tends uniformly to zero on $[0,2^{n/2}]$ at both ends of
the range of $\lambda$. Thus for $L$ sufficiently large depending
on $n$ the pulled back sets have $K\ge B^n/2$ and $K_w=o(B^n)$.
\end{proof}

\end{document}